%% file: manuscript.tex
\documentclass[11pt,a4paper]{article}
\input{style}
\newcommand{\lefthead}{Fedor B. Lyudogovskiy}
\newcommand{\righthead}{Partitions with five neighbours}
\newcommand{\footname}{Rises and falls}
\hypersetup{pdftitle={Rises and Falls in the Number of Partitions with Five Neighbours},
 pdfauthor={Fedor B. Lyudogovskiy},pdfsubject={Partition graphs and the divisor function},
 pdfkeywords={integer partitions, partition graph, divisor function, sign patterns, natural density}}
\begin{document}
\body\thispagestyle{empty}
\pdfbookmark[0]{Rises and Falls in the Number of Partitions with Five Neighbours}{title}
{\sffamily\bfseries\fontsize{23.8}{27.5}\selectfont\color{ink}Rises and Falls in the Number of\\
\textcolor{sea}{Partitions with Five Neighbours}\par}
\vspace{4pt}
{\fontsize{13}{16}\selectfont Fedor B. Lyudogovskiy\par}
{\smallnote 28 December 2026\par}
\vspace{5pt}
{\fontsize{10.9}{15.2}\selectfont\lead{Abstract.}
Let $D_5(n)$ count the partitions of $n$ from which exactly five other partitions can be obtained by moving one cell of the Ferrers diagram. We express $D_5(n)$ in terms of the divisor summatory function. Although $D_5(n)\sim 2n\log n$, strict rises and strict falls each have natural density $1/2$. Among steps starting at $n\le X$, the mean rise is asymptotic to $8\log X$ and the mean size of a fall to $4\log X$. For a fixed integer step $h\ge1$, the density of falls is $q/(h+q)$, where $q=\min(h,3)$. For unit steps we determine the density of every fixed word of strict signs and give bounds for the lengths of runs. For a fixed step or pattern, the error in the frequency is $O((\log\log X)^{-1/2})$, with a constant depending on the step or the pattern length. We prove a joint estimate for signs of linear forms in shifted divisor counts. For fixed shifts and a fixed bound on the normalised coefficients and additive terms, the estimate is uniform in the number of forms.\par}
\vspace{5pt}
\heading{1}{Introduction}
How many different partitions can we reach from $(4,2,2)$ by moving one cell of its Ferrers diagram? A cell taken from the first row has two possible destinations. A cell taken from the bottom row has three. All five moves give different partitions.
\fig{neighbours}{\term{Figure 1.} The diagram of $(4,2,2)$ and its five neighbours. A diagonal stroke marks the new position of the cell.}
The conjugate partition $(3,3,1,1)$ also has five neighbours. These are the only two examples for $n=8$, and there are none for smaller $n$. Starting at $n=8$, the values of $D_5(n)$ are
\[
  2,\ 2,\ 6,\ 6,\ 10,\ 10,\ \underbrace{18,\ 16}_{n=14,\,15},\ 20,\ 24,\ 32,\ 28,\ 36,\ 36,\ 48,\ 48,\ \ldots
\]
How often does the count fall, and what accounts for its overall growth? Both questions lead to the same difference. Write $\tau(t)$ for the number of positive divisors of $t$. We shall prove that, for $n\ge4$,
\begin{equation}\label{step}
 \frac{D_5(n+1)-D_5(n)}2=2\tau(n-1)-\tau(n+2)-4\ind{n\text{ is odd}}.
\end{equation}
At $n=14$ the right-hand side is $2\cdot2-5=-1$, giving the first fall, from $18$ to $16$. For almost all $n$, the order of the two divisor counts alone determines the sign. When we add up the sizes of the rises, the factor of two on the first count matters.

\start{2}{Low degrees in the partition graph}
Write a partition $\lambda\vdash n$ as a weakly decreasing sequence of positive row lengths. When comparing partitions, append zeros on the right. We write $[P]$ for the indicator of a statement $P$. In the simple graph $G_n$, two partitions $\lambda,\mu\vdash n$ are adjacent if and only if
\[
                  \sum_{j\ge1}|\lambda_j-\mu_j|=2.
\]
Indeed, since both diagrams have the same area, one row must lose a cell and another must gain one. Equivalently, the intersection of the two diagrams has area $n-1$. We count each neighbour once. Put
\[
 \mathcal D_k(n)=\{\lambda\vdash n:\deg_{G_n}\lambda=k\},
 \qquad D_k(n)=|\mathcal D_k(n)|.
\]
Problem 5.8 in \cit{land}{2} asks for the asymptotic behaviour of the entire degree distribution. Here we determine the first six columns of the histogram, starting with degree one. The fifth column yields \eqref{step}. This identity connects the frequencies of rises and falls (\Sref{4} and \Sref{5}), their sizes (\Sref{6}) and the lengths of runs (\Sref{7}). The qualitative result in \Sref{4} suffices to compute the densities. The joint sign estimate in \pTwo\ of the appendix gives the rate of convergence.

\sub{Corners of the diagram}
Let $s_1>\dots>s_r>0$ be the distinct part sizes, with multiplicities $m_1,\dots,m_r$. Set $s_{r+1}=0$ and $g_i=s_i-s_{i+1}$. The degree formula of \cit{loc}{1, Proposition 3.6} is
\begin{equation}\label{deg}
 \deg\lambda=r(r+1)-\sum_{i=1}^{r}\bigl(\ind{m_i=1}+\ind{g_i=1}\bigr).
\end{equation}
See also \cit{prof}{4, Theorem 2.2} and \cit{sup}{5, Propositions 4.2 and 4.4}. To recall the count, we may remove a cell from the last row of any block of equal rows and add a cell to the first row of any block or to a new row. Of these $r(r+1)$ pairs, we discard moves within a one-row block and moves to the next block across a gap of one. The latter include moves to a new row when $s_r=1$. In each such move, reordering the row lengths would restore the original diagram. For a valid move, the two diagrams determine both cells uniquely.

For $r=1$ the diagram is a rectangle. For $n\ge2$, the single row and the single column are the only
vertices of degree one \cit{land}{2, Proposition 2.8}.
Every other rectangle has degree two \cit{ears}{3, Proposition 3.3}. For $r\ge3$ the degree is at least $r(r-1)$, with equality only for the staircase $(r,r-1,\ldots,1)$. Thus $(3,2,1)$ is the only partition with at least three part sizes and degree at most six.

\sub{Reading the degree table}
The sole vertex of $G_1$ has degree zero. The degrees are $1,1$ for $n=2$ and $1,1,2$ for $n=3$. The data in Clark Kimberling's \oeis{366597} begin with a zero, whereas the example and the program give a one. We skip the first entry and read the rows for $n\ge2$ from degree one onwards, padding short rows with zeros on the right. We set $D_0(1)=1$ and $D_k(1)=0$ for $k>0$ separately. In particular, $D_5$ begins with seven zeros.

\start{3}{Marked parts and the divisor function}
Let $T(x)=\sum_{1\le j\le x}\tau(j)$ and $\ep_n=\ind{n\text{ is odd}}$. The sequence $T(n)$ is \oeis{006218} in the OEIS. In this section $n\ge4$, and we sometimes write $D_k$ for $D_k(n)$.
\theo{thm1}{Theorem 1}For every integer $n\ge4$,
\begin{equation}\label{mark}
 T(n-1)=D_2(n)+D_4(n)+\tfrac12 D_5(n)+4+3\ep_n .
\end{equation}
\pf When $r=2$, write $\lambda=((x+y)^u,y^v)$, with exponents denoting multiplicities. Counting cells and applying \eqref{deg} to the positive integer quadruple $(u,v,x,y)$ gives
\begin{equation}\label{quad}
        n=ux+(u+v)y,\qquad
        \deg\lambda=6-\#\{\text{entries equal to one}\}.
\end{equation}
Four ones would give $n=3$. Thus the only vertices of degree two for $n\ge4$ are the rectangles with both sides greater than one, giving $D_2=\tau(n)-2$. If exactly three entries are one, the remaining entry is $n-2$ when it is $v$ or $x$. If it is $u$ or $y$, it equals $(n-1)/2$, which requires odd $n$. Hence $D_3=2+2\ep_n$.

Mark one position whose entry is one. There are $3D_3+2D_4+D_5$ marked quadruples. Conjugation takes $(u,v,x,y)$ to $(y,x,v,u)$, carrying the mark with its entry. Exactly half the marks therefore fall on multiplicities. Each of these selects a part that occurs just once.
\fig{marked}{\term{Figure 2.} Either part of $(5,3)$ can be marked. Removing the marked row leaves a rectangle of area $j$.}
Deleting the marked part leaves a non-empty rectangle of area $j<n$. Conversely, take any of the $T(n-1)$ such rectangles, adjoin a part of size $n-j$ and mark it. This construction fails precisely when the new part equals the width $d$ of the rectangle. Each proper divisor $d$ of $n$ rules out one rectangle, of height $n/d-1$. Thus
\[
           \tfrac12(3D_3+2D_4+D_5)=T(n-1)-\tau(n)+1 .
\]
Substituting for $D_2$ and $D_3$ proves \eqref{mark}.\fin
Write $H_j=H_j(\lambda)$ for the number of hooks of length $j$.
We have $H_1=r$. Each block with $m_i\ge2$ gives one vertical hook
of length two, and each gap $g_i\ge2$ gives one horizontal hook of
length two. These account for all such hooks. Thus \eqref{deg}
reads $\deg\lambda=2\binom{H_1}{2}+H_2$. For $r=2$ there are
$4-H_2$ possible marks. Anible and Keith \cit{hook}{6, Theorem 5}
evaluate the sum of $\binom{H_1}{k}H_2$ over $\lambda\vdash n$
for $k>1$. Our count for a single mark uses two further steps. We delete the marked row and exclude equal widths.

\nextp{3b}{Explicit formulae for the first six columns}
Now mark two positions occupied by ones in \eqref{quad}. The two free entries may also equal one. A partition of degree three admits three choices of marks, and one of degree four admits a single choice. Thus \go{tab:1}{Table~1} counts $3D_3+D_4$.
\tnote{1}{Solutions in positive integers. For each pair of conjugate cases we give the equation for the first case.}
\tableft
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Free positions & Equation & Solutions per case\\\midrule
$u,v$ or $x,y$ & $2u+v=n$ & $\fl{(n-1)/2}$\\
$u,x$ or $v,y$ & $u(x+1)=n-1$ & $\tau(n-1)-1$\\
$u,y$ & $(u+1)(y+1)=n+1$ & $\tau(n+1)-2$\\
$v,x$ & $v+x=n-1$ & $n-2$\\
\bottomrule
\end{tabular*}\tabend
In the second row we exclude the factorisation with $x+1=1$. In the third row both factors must exceed one. Conjugation exchanges the two choices of free positions in each of
the first two rows and preserves the set of free positions in each
of the last two rows. Counting the rows with multiplicities
$2,2,1,1$ gives
\[
 3D_3+D_4=2n+2\tau(n-1)+\tau(n+1)-8+\ep_n.
\]
Subtracting $3D_3=6+6\ep_n$ gives
$D_4=2n+2\tau(n-1)+\tau(n+1)-14-5\ep_n$.
Substituting this and $D_2=\tau(n)-2$ in \eqref{mark} yields
\[
 D_5/2=T(n-1)-\tau(n)-2\tau(n-1)-\tau(n+1)-2n+12+2\ep_n .
\] To express $D_5$ in terms of two values of $T$, use
\[
  T(n+1)-T(n-2)=\tau(n-1)+\tau(n)+\tau(n+1).
\]
Write $Q(n)$ for the number of partitions of $n$ with exactly two distinct part sizes and $\sigma(n)$ for the sum of the positive divisors of $n$. Combining these counts with \Sref{2}, we obtain, for $n\ge4$,
\begin{equation}\label{six}
\begin{aligned}
 D_1(n)&=2,\qquad D_2(n)=\tau(n)-2,\qquad D_3(n)=2+2\ep_n,\\
 D_4(n)&=2n+2\tau(n-1)+\tau(n+1)-14-5\ep_n,\\
 D_5(n)&=2\bigl(2T(n-2)-T(n+1)-2n+12+2\ep_n\bigr),\\
 D_6(n)&=Q(n)-D_3(n)-D_4(n)-D_5(n)+\ind{n=6}.
\end{aligned}
\end{equation}
The last line includes the staircase $(3,2,1)$. For $Q(n)$ (\oeis{002133}), Keith \cit{keith}{7, \S2, (1)} gives
\begin{equation}\label{qpart}
  2Q(n)=\sum_{j=1}^{n-1}\tau(j)\tau(n-j)-\sigma(n)+\tau(n).
\end{equation}
Indeed, the convolution counts ordered pairs of rectangles of total area $n$. If both have width $d\mid n$, there are $n/d-1$ ways to split their combined height into two positive summands in order. These pairs contribute $\sigma(n)-\tau(n)$ in all. For distinct widths each partition is counted in both orders. We follow Keith in tracing the identity to MacMahon, Andrews and Dilcher. As Keith points out, Dilcher's version takes a different form.

For example, at $n=8$ we find $(D_1,\ldots,D_6)=(2,2,2,9,2,0)$. In \eqref{mark} this gives
\[ T(7)=2+9+1+4=16. \]

\nextp{3c}{Squares, the divisor problem and first differences}
\sub{Conjugate pairs}
A vertex of degree five has just one entry equal to one in \eqref{quad}. Conjugation moves this entry to a different position. Hence $D_5(n)/2$ counts conjugate pairs. By \eqref{six},
\[
 \frac{D_5(n)}2\equiv T(n+1)\pmod 2.
\]
The divisors of $t$ come in pairs $d,t/d$, with a single unpaired divisor precisely when $t$ is a square. It follows that
\begin{equation}\label{mod}
 D_5(n)\equiv 2\fl{\sqrt{n+1}}\pmod 4\qquad(n\ge4).
\end{equation}
For instance, the number of pairs is odd for $8\le n\le14$ and even for $15\le n\le23$.

\sub{The size of the fifth column}
Let $\gamma$ be Euler's constant and put $\Delta(x)=T(x)-x\log x-(2\gamma-1)x$ for $x\ge1$. All logarithms are natural unless a base is indicated. Expressing both sums in \eqref{six} in terms of $T(n)$ gives the exact identity
\begin{align*}
 D_5(n)-2n\log n-(4\gamma-6)n-2\Delta(n)
  ={}&24+4\ep_n-4\tau(n-1)\\[-2pt]
     &{}-4\tau(n)-2\tau(n+1).
\end{align*}
For every $\eta>0$ we have $\tau(t)\ll_\eta t^\eta$. Indeed, if $p^\eta\ge2$, then $e+1\le 2^e\le p^{e\eta}$. For each of the finitely many remaining primes, $(e+1)p^{-e\eta}$ is bounded as $e$ varies. Multiplying over the primes and applying the bound above gives
\begin{equation}\label{dir}
 D_5(n)=2n\log n+(4\gamma-6)n+2\Delta(n)+O_\eta(n^\eta).
\end{equation}
Dirichlet's estimate $\Delta(x)=O(\sqrt x)$, see \cit{dlmf}{8, 27.11.2}, yields $D_5(n)\sim2n\log n$. Moreover, for each fixed $\theta>0$ the remainder after the first two terms is $O(n^\theta)$ if and only if $\Delta(n)=O(n^\theta)$ at integer arguments. In both directions apply \eqref{dir} with some $0<\eta<\theta$.

\sub{The first difference}
As $n$ increases by one, the terms $2T(n-2)$ and $-T(n+1)$ in $D_5(n)/2$ change by $2\tau(n-1)$ and $-\tau(n+2)$. The remaining terms contribute $-2+2(1-2\ep_n)=-4\ep_n$, proving \eqref{step}. The gap of three between the arguments means that the same divisor count occurs with opposite signs in two differences three steps apart.

\sub{A constraint on three columns}
Put $\delta_k(n)=D_k(n+1)-D_k(n)$. Taking first differences in \eqref{mark} gives
\[
  \delta_2(n)+\delta_4(n)+\tfrac12\delta_5(n)=\tau(n)-3+6\ep_n\ge0.
\]
Here $\tau(n)\ge3$ for even $n\ge4$. Thus the three columns cannot all fall at once. They can all rise, as they do from $n=7$ to $n=8$, when $(D_2,D_4,D_5)$ changes from $(0,7,0)$ to $(2,9,2)$.

\start{4}{Ordering shifted divisor counts}
For large $X$ put $N=\fl X$, $U=\log X$ and $L=\log U$. In the auxiliary results and the appendix we choose $m$ uniformly from $\{3,\ldots,N\}$. Fix distinct non-negative integers $a_1,\ldots,a_s$ and write
\[
 t_i=\tau(m+a_i),\qquad Z_i=\lgt t_i=\frac{\log t_i}{\log 2},\qquad L_m=\llg m.
\]
\theo{lem1}{Lemma 1}Each of the $s!$ strict orderings of $t_1,\ldots,t_s$ has limiting probability $1/s!$. For any fixed $C>1$, with probability $1-o(1)$ the minimum exceeds $C$ and, in every pair, the larger value exceeds $C$ times the smaller.

\pf Apply Tanaka's multivariate Erd\H{o}s--Kac theorem \cit{tan}{9, Theorem A, p.~1}. The vector
\[
 \left(\frac{\omega(m+a_i)-L_m}{\sqrt{L_m}}\right)_{1\le i\le s}
\]
converges in distribution to a vector of independent standard normal variables. Here $\omega(t)$ is the number of distinct prime divisors of $t$. The polynomials $x+a_i$ have integer coefficients and positive degree, are positive for $x\ge1$ and are pairwise coprime in $\mathbb Q[x]$. Each has just one irreducible factor in the factorisation \cit{tan}{9, (1.1)}. It suffices to apply the theorem to bounded boxes and then let the boxes exhaust the space. The change in normalisation contributes a factor $X/(N-2)$ tending to one. See also \cit{els}{10, Corollary 1.9}.

For $e\ge1$ we have $2\le e+1\le 2^e$. Writing $\Omega(t)$ for the number of prime factors of $t$ counted with multiplicity, we obtain
\begin{equation}\label{res}
 0\le Z_i-\omega(m+a_i)\le R(m+a_i),\qquad
 R(t)=\Omega(t)-\omega(t)=\sum_{p^e\mid t,\, e\ge2}1.
\end{equation}
Counting multiples from one onwards gives
\[
 \E R(m+a_i)\le\frac{N+a_i}{N-2}\sum_{p}\sum_{e\ge2}p^{-e}=O(1),
\]
where $p$ runs over the primes. Since $L_m\to\infty$ in probability, the correction divided by $\sqrt{L_m}$ tends to zero in probability. Indeed, we can first bound $R$ by a large constant outside a set of small probability using Markov's inequality, and then let $X$ tend to infinity.

Thus the same normal limit holds with $Z_i$ in place of $\omega(m+a_i)$. The boundaries of the regions specifying strict orders have Gaussian measure zero. The normalised difference of two coordinates has a continuous limiting distribution, while $\log_2 C/\sqrt{L_m}\to0$ in probability. Hence $\Prob(|Z_i-Z_j|\le\log_2 C)\to0$ for $i\ne j$. The assertion about the minimum follows from $Z_i/L_m\to1$ in probability.\fin
\note{For consecutive arguments Tanaka \cit{tan}{9, pp.~18--19} gives the joint normal limit for $\omega$ in Theorem 4 and the ordering law in Theorem 7. He credits both to LeVeque \cit{lev}{21} and states that Theorem 7 extends to $\tau$, deferring the proof. Restricting a uniform permutation gives the ordering law on any fixed subset of positions. For signs of sums we also need the assertion about ratios.}

\nextp{4b}{How often does the count fall?}
\fontsize{11.35}{15.6}\selectfont\setlength{\parskip}{4.4pt}
Consider any finite family of real forms $F_\nu=\sum_i c_{\nu i}t_i+b_\nu(m)$. The coefficients are constant in $m$, and each form has a non-zero coefficient. Divide each form, including its additive term, by the smallest absolute value of a non-zero coefficient in that form. Suppose that all coefficients and additive terms are now bounded in absolute value by a fixed $B\ge1$.

Choose one uniformly random ordering of the indices. Give each form the sign of the coefficient at the last index of its support. To justify this rule, order the $t_i$ from smallest to largest and apply \go{lem1}{Lemma~1} with $C>2(s+1)B$. Outside a common exceptional set of probability $o(1)$, the last term of each support dominates all the other terms combined, including the additive term. Hence the probability of any sign event differs from its model value by $o(1)$. The independent proof in \pTwo\ gives an error of $O_{s,\mathbf a,B}(L^{-1/2})$, uniformly in the number of forms.

\theo{thm2}{Theorem 2}Fix an integer $h\ge1$ and put $q=\min(h,3)$ and $V_n=D_5(n+h)-D_5(n)$. Among the integers $4\le n\le X$, the proportions of rises, falls and ties satisfy
\begin{equation}\label{density}
 \frac1{N-3}\bigl(\#\{V_n>0\},\,\#\{V_n<0\},\,\#\{V_n=0\}\bigr)
 =\left(\frac{h}{h+q},\frac{q}{h+q},0\right)+O_h(L^{-1/2}).
\end{equation}
\pf Set $m=n-1$ and use the shifts themselves as indices, writing $t_i=\tau(m+i)$. Omitting $m=N$ changes any probability by at most $1/(N-2)$. Summing \eqref{step} gives
\begin{equation}\label{cancel}
 \frac{V_n}2=2\sum_{i=0}^{h-1}t_i-\sum_{i=3}^{h+2}t_i-C_n=A_n-B_n-C_n,
\end{equation}
where
\[
 A_n=2\sum_{i=0}^{q-1}t_i+\sum_{i=q}^{h-1}t_i,\qquad
 B_n=\sum_{i=\max(h,3)}^{h+2}t_i,\qquad C_n=4\sum_{i=0}^{h-1}\ep_{n+i}.
\]
Empty sums are zero. The intervals overlap only for $h\ge4$, with coefficient $2-1=1$ on $3\le i\le h-1$. Apply \pTwo\ with $s=h+q$ active shifts and $B=4h$, since $|C_n|\le4h$. Each active index is equally likely to come last. Of these, $h$ give a rise and $q$ give a fall, proving~\eqref{density}.\fin

For $h=1,2,3$ the proportion of falls tends to $1/2$. For $h=4$ we compare $2t_0+2t_1+2t_2+t_3$ with $t_4+t_5+t_6$, allowing for $C_n$. The limiting probability of a fall is $3/7$. The sums of the weights, $7$ and $3$, will determine the sizes of the changes in \Sref{6}.

\sub{Simultaneous changes}
For $\delta_k=D_k(n+1)-D_k(n)$ and $(a,b,c,d)=(t_0,t_1,t_2,t_3)$, \eqref{six} gives
\[
 \delta_2=c-b,\qquad \delta_4=2b+d-2a-c-3+10\ep_n,\qquad
 \delta_5/2=2a-d-4\ep_n.
\]
As $-3+10\ep_n$ is $-3$ or $7$, \pTwo\ with $s=4$, $B=7$ gives the joint sign law for $(\delta_2,\delta_4,\delta_5)$.
\[
\begin{array}{l|cccccccc}
 \text{Signs} & {+}{+}{+} & {+}{+}{-} & {+}{-}{+} & {+}{-}{-} & {-}{+}{+} & {-}{+}{-} & {-}{-}{+} & {-}{-}{-}\\\hline
 \text{Density} &0 &1/8&1/4&1/8&1/8&1/4&1/8&0
\end{array}
\]
In the model the first and third signs compare disjoint pairs. When they agree, the middle sign is the opposite one. Otherwise it depends on which pair contains the maximum, and each pair is equally likely to do so.

\start{5}{Prescribed sign patterns}
Let $w=w_0\ldots w_{\ell-1}$ be a word of length $\ell\ge1$ over $\{+,-\}$. We seek the proportion of starting indices $4\le n\le X$ for which
\[
  \sgn(D_5(n+j+1)-D_5(n+j))=w_j\qquad (0\le j<\ell).
\]
We measure length in steps. A word of length $\ell$ spans $\ell+1$ terms of the sequence.

Give vertex $j$ the value $\tau(n-1+j)$ for $0\le j\le\ell+2$. Join $j$ to $j+3$ for $0\le j<\ell$. Rank the values in increasing order. By \eqref{step}, in the permutation model a minus sign requires a \emph{rise} in rank from $j$ to $j+3$, and a plus sign requires a \emph{fall}. Direct each edge from the lower rank to the higher one. The underlying graph consists of three paths, one for each residue class modulo three. A path may consist of a single vertex.
\fig{paths}{\term{Figure 3.} For $w={-}{+}{-}{+}$ the middle vertex on the first path has the highest rank on that path. The fractions of admissible orders below the paths multiply to $1/12$.}
Read off the letters in positions $j\equiv r\pmod3$ to obtain $w^{(r)}$. Write $m_r=|w^{(r)}|$ and $b_r=m_r+1$. Let $e(v)$ count the permutations of $|v|+1$ ranks with descents precisely at the plus signs of $v$. Set $e(\varnothing)=1$.

\theo{cor1}{Corollary 1}For each fixed word $w$, the proportion of occurrences is $p(w)+O_\ell(L^{-1/2})$, where
\begin{equation}\label{word}
 p(w)=\prod_{r=0}^2\frac{e(w^{(r)})}{b_r!}
     =\frac{\#\{\text{linear extensions of the order defined by the arrows}\}}{(\ell+3)!}.
\end{equation}
\pf For every choice of the three local orders, there are $(\ell+3)!/\prod_r b_r!$ ways to distribute the global ranks among the paths. Apply \pTwo\ once to all $\ell$ forms in \eqref{step}, with $s=\ell+3$, shifts $0,\ldots,\ell+2$ and $B=4$. This gives both expressions and the stated error. Every orientation of a forest is acyclic, so $p(w)>0$ for every word.\fin

To evaluate $e(v)$ put $b=|v|+1$ and $S=\{i:v_{i-1}=+\}$. Let $d_i$ be the successive differences in the ordered set $\{0,b\}\cup J$. MacMahon's formula \cit{mac}{11, Lemma 2.2} gives
\[
      e(v)=\sum_{J\subseteq S}(-1)^{|S|-|J|}\frac{b!}{\prod_i d_i!}.
\]
Indeed, allowing descents only in $J$ leaves increasing blocks of lengths $d_i$. Choose the ranks for these blocks and apply inclusion--exclusion.

\nextp{5b}{Monotone runs and alternating patterns}
For $\ell\le3$ the comparisons involve disjoint pairs, so all $2^\ell$ words have the same limiting probability. Dependence first appears at the fourth step. If the signs at positions $0$ and $3$ agree, the path on three vertices admits one of the six possible orders. If they differ, it admits two. Each word of length four therefore has density $1/24$ in the first case and $1/12$ in the second.

\sub{Monotone runs}
Put $b=\ell+3$. Then $b_r=\ce{(b-r)/3}$. For $\ell$ consecutive falls, each path admits a unique local order. The same holds for $\ell$ consecutive rises. The density of each of these two words is
\begin{equation}\label{mono}
 p_\ell=\frac1{b_0!\,b_1!\,b_2!}
       =\frac{\text{\oeis{022916}}(b)}{b!}
       =\frac1{\text{\oeis{264557}}(b)}.
\end{equation}
The multinomial coefficient $b!/\prod_r b_r!$ in Kimberling's \oeis{022916} counts permutations whose entries increase when read at intervals of three positions, an interpretation due to J.~Arndt. In R.~H.~Hardin's \oeis{264557}, the numbers $0,\ldots,b-1$ are arranged in a column in non-decreasing order of their residues modulo three. The order within each block is arbitrary, giving the product of factorials recorded by A.~P.~Heinz.

\sub{Alternating patterns}
Let $E_j$ count alternating permutations of length $j$ starting with a rise, with $E_1=1$. A shift of three reverses parity, so an alternating word also alternates along each path. Reversing the ranks within individual paths as needed makes each path with an edge start with a rise. This is precisely the condition in Heinz's \oeis{367336}. For each of the two alternating words we obtain
\begin{equation}\label{alt}
       p_{\rm alt}(\ell)=\prod_{r=0}^2\frac{E_{b_r}}{b_r!}
                        =\frac{\text{\oeis{367336}}(b)}{b!}.
\end{equation}
For $\ell\ge1$ the union of the two events has twice this density. All these densities count windows. A longer run contains several overlapping windows of any shorter length.

For example, at $\ell=8$ the three paths have $4,4,3$ vertices. A monotone word allows just one order on each path. An alternating word allows $E_4E_4E_3=5\cdot5\cdot2=50$ choices of local orders. Its density is therefore $50$ times that of a monotone word, as in \go{tab:2}{Table~2}.
\medskip\tnote{2}{Numbers of vertices on the three paths and densities for a single word of each type.}
\tableft
\renewcommand{\arraystretch}{1.48}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrcrrrr@{}}
\toprule
$\ell$ & $b$ & $(b_0,b_1,b_2)$ & $b!\,p_\ell$ & $b!\,p_{\rm alt}$ & $p_\ell$ & $p_{\rm alt}$\\\midrule
1&4&$(2,1,1)$&12&12&$1/2$&$1/2$\\
3&6&$(2,2,2)$&90&90&$1/8$&$1/8$\\
4&7&$(3,2,2)$&210&420&$1/24$&$1/12$\\
8&11&$(4,4,3)$&$11\,550$&$577\,500$&$1/3456$&$25/1728$\\
\bottomrule
\end{tabular*}\tabend

\start{6}{The sizes of rises and falls}
As in \go{thm2}{Theorem~2}, let $V_n=D_5(n+h)-D_5(n)$ and $q=\min(h,3)$. Write $v_+=\max(v,0)$ and put
\[
 P_h(X)=\sum_{4\le n\le X}(V_n)_+,\qquad
 N_h(X)=\sum_{4\le n\le X}(-V_n)_+,\qquad
 \alpha=2(\sqrt2-1).
\]
The sums count steps by their starting index. The endpoint may exceed $X$.

\theo{thm3}{Theorem 3}Uniformly for integers $1\le h\le X-2$, with absolute implied constants,
\begin{equation}\label{sums}
 \begin{aligned}
 P_h(X)&=2(h+q)XU+O(hXU^\alpha),\\
 N_h(X)&=2qXU+O(hXU^\alpha).
 \end{aligned}
\end{equation}
\pf In the notation of \eqref{cancel} let $W_n=\min(A_n,B_n)$. Since $0\le C_n\le4h$ and the map $v\mapsto v_+$ is $1$-Lipschitz,
\[
 \tfrac12(V_n)_+=A_n-W_n+O(h),\qquad
 \tfrac12(-V_n)_+=B_n-W_n+O(h).
\]
For $0\le i\le X$, Dirichlet's formula gives, uniformly in $i$,
\[
 \sum_{m=3}^{N-1}\tau(m+i)=T(N-1+i)-T(2+i)=XU+O(X).
\]
To see the uniformity, write $t=Xu$ in both main terms and use the boundedness of $u\log u$ on $[0,2]$, with its continuous extension at zero. The weights in $A_n$ and $B_n$ sum to $h+q$ and $q$, respectively. It remains to estimate the loss common to the two sums.

\sub{A uniform bound for pairs}
For distinct integers $0\le i,j\le X$ and $0\le a\le1$, Hall and Tenenbaum \cit{ht}{12, Lemma 3, pp.~378--379} give the following estimate with an absolute implied constant.
\begin{equation}\label{corr}
 \sum_{m\le X}\{\tau(m+i)\tau(m+j)\}^a
 \ll XU^{2(2^a-1)}H(|i-j|),\qquad
 H(k)=\frac{\sigma(k)}k.
\end{equation}
Here $m$ runs over the positive integers up to $X$. To see the uniformity, first consider $a=0$. The bound follows from $H(k)\ge1$. For $0<a\le1$ define the multiplicative function $g_a$ by
\[
 g_a(1)=1,\qquad g_a(p^e)=(e+1)^a-e^a\quad(e\ge1),\qquad\text{so that}\quad
 \tau(v)^a=\sum_{d\mid v}g_a(d).
\]
The last identity follows by telescoping at each prime. By concavity, $g_a(d)$ lies in $[0,1]$ and is non-increasing in each prime exponent.

At least half the weight comes from divisors $d\le\sqrt v$. In the strict cut-off $d<z$ of \cit{ht}{12, Lemma 2, (1), pp.~377--378}, take $z=\fl{\sqrt v}+1/2$ to include the middle divisor when $v$ is a square. Indeed, choose a divisor $d$ of $v$ uniformly. Its prime exponents are independent and uniform over their respective ranges. Both $g_a(d)$ and $\ind{d\le\sqrt v}$ are non-increasing in each exponent. We claim that their covariance is non-negative.

\nextp{6a}{Divisor pairs and the common loss}
For one coordinate, let $Z'$ be an independent copy of $Z$. For non-increasing functions $f_1,f_2$,
\[
 2\operatorname{Cov}(f_1(Z),f_2(Z))
 =\E\big[(f_1(Z)-f_1(Z'))(f_2(Z)-f_2(Z'))\big]\ge0.
\]
For several coordinates, condition on the last one. The conditional covariance is non-negative by induction, and the two conditional means are non-increasing functions of that coordinate. The covariance of the means is therefore non-negative as well. Since complementary divisors give $\Prob(d\le\sqrt v)\ge1/2$, we obtain
\[
 \sum_{\substack{d\mid v\\ d\le\sqrt v}}g_a(d)\ge\tfrac12\sum_{d\mid v} g_a(d)=\tfrac12\tau(v)^a .
\]

Apply this inequality to both arguments in \eqref{corr}. For $d,e\le\sqrt{2X}$ put $r=\gcd(d,e)$. The conditions $d\mid m+i$ and $e\mid m+j$ are compatible precisely when $r\mid |i-j|$. In that case the Chinese remainder theorem gives one residue class modulo $de/r$, hence at most
\[
 Xr/(de)+1\le 3Xr/(de)
\]
solutions, since $de\le 2X$. Write $d=ru$, $e=rv$. Using $g_a(ru)\le g_a(u)$ and the analogous bound for $rv$, we may drop the coprimality condition on $u,v$ and enlarge their ranges to obtain
\[
 \sum_{1\le m\le X}\{\tau(m+i)\tau(m+j)\}^a
 \le 12X\sum_{r\mid |i-j|}\frac1r
     \left(\sum_{1\le u\le\sqrt{2X}}\frac{g_a(u)}u\right)^2 .
\]
The outer divisor sum is $H(|i-j|)$. For $2\le y\le 2X$, Mertens' formula \cit{dlmf}{8, 27.11.8} gives
\[
 \sum_{1\le u\le y}\frac{g_a(u)}u
 \le\prod_{p\le y}\left(1+\frac{2^a-1}{p}+O(p^{-2})\right)
 \ll U^{2^a-1}.
\]
The constants are absolute since $0\le g_a(p^e)\le1$ and $0\le 2^a-1\le1$. This proves \eqref{corr}.

\sub{Summing over the shifts}
After cancellation, the index sets $I$ and $J$ of $A_n$ and $B_n$ are disjoint and $h+2\le X$. Hence
\[
 W_n\le\sqrt{A_nB_n}\le\sqrt2\sum_{i\in I,\,j\in J}\sqrt{t_it_j}.
\]
For fixed $j\in J$ the distances $j-i$ are distinct positive integers
at most $h+2$. Thus
\[
 \sum_{i\in I,\,j\in J}H(j-i)
 \le q\sum_{k\le h+2}H(k)
 = q\sum_{d\le h+2}\frac1d\fl{\frac{h+2}{d}}
 \le q(h+2)\zeta(2)\ll h,
\]
since $q\le3$. Now \eqref{corr} with $a=1/2$ gives
$\sum_{4\le n\le X}W_n\ll hXU^\alpha$, proving \eqref{sums}.\fin
The divisor counts in the two groups need not be independent. Their interaction enters through the sum of the minima. The main terms use only the divisor summatory function, and the error requires only pairs drawn from different groups.

\nextp{6b}{Conditional means and net growth}
\fontsize{11.35}{15.6}\selectfont\setlength{\parskip}{4.4pt}
Let $u_h$ and $v_h$ count the strict rises and strict falls among $4\le n\le X$. When the denominators are non-zero, define the conditional means by $\Upos=P_h/u_h$ and $\Uneg=N_h/v_h$. Ties enter neither denominator.

\theo{cor2}{Corollary 2}For every fixed integer $h\ge1$,
\begin{equation}\label{av}
 \Upos\sim\frac{2(h+q)^2}{h}\log X,\qquad
 \Uneg\sim 2(h+q)\log X,\qquad
 \frac{\Upos}{\Uneg}\longrightarrow1+\frac qh .
\end{equation}
\pf Divide the sums in \eqref{sums} by the corresponding counts from \eqref{density}. Both asymptotic formulae have relative error $O_h(L^{-1/2})$, since $U^{\alpha-1}=o(L^{-1/2})$.\fin

For $h=1$, rises and falls each account for half the steps in the limit. The mean rise is asymptotic to $8\log X$ and the mean size of a fall to $4\log X$. We have
\[
 P_1+N_1=6X\log X+O(XU^\alpha),\qquad
 P_1-N_1=D_5(\fl X+1)-D_5(4)\sim 2X\log X.
\]
The sum is the total variation over these steps. For any positive integer $h$, subtracting the two shifted sums gives the exact identity
\begin{equation}\label{tele}
 P_h-N_h=\sum_{j=1}^h\bigl(D_5(\fl X+j)-D_5(3+j)\bigr).
\end{equation}

\sub{Growing step sizes}
The asymptotic formula $P_h\sim2(h+q)XU$ holds uniformly throughout the range of \eqref{sums}. For $N_h$, \eqref{sums} alone gives an asymptotic formula when $h=o(U^{1-\alpha})$. A second estimate for the common loss extends this range. Let $\theta=2\log 2-1$ and $w=w(X)\to\infty$. Uniformly for
\[
      1\le h\le \exp(\theta L-w\sqrt L),
\]
we have $\sum_n W_n=o(XU)$ and hence $N_h\sim2qXU$. Hall \cit{hallmax}{24}, as reported in \cit{ht}{12, p.~375}, found the same scale for the mean of the maximum of consecutive divisor counts. See also \cit{ht}{12, Theorem 1} with $\beta=2$. Here we estimate the total loss after cancellation in \eqref{cancel}.

To prove this, suppose the range is non-empty and put $d=w/(2\sqrt L)$, $t=2\log2-d$ and $\delta=d/2$, so $0<d\le\theta/2$ for large $X$. Subadditivity of $\min(A_n,x)$ for $x\ge0$ gives $W_n\le\sum_{j\in J}\min(A_n,t_j)$. For $t_j\le U^t$ bound the summand by $U^{t\delta}t_j^{1-\delta}$, and for $t_j>U^t$ by $A_nt_jU^{-t}$.

Uniformly for $0<a\le1$, we have $\sum_{u\le 2X}\tau(u)^a\ll XU^{2^a-1}$. Indeed, counting multiples gives the upper bound
$2X\sum_{1\le d\le2X}g_a(d)/d$, and the same Euler product estimate
as in the proof of \eqref{corr} applies up to $2X$. The small values of $t_j$ use this estimate with $a=1-\delta$. For the large values, \eqref{corr} with $a=1$ and the sum over $H(j-i)$ above give $\sum_n\sum_{j\in J}A_n t_j\ll hXU^2$. Hence
\[
 \frac{\sum_n W_n}{XU}\ll U^{2^{1-\delta}-2+t\delta}+hU^{1-t}
 \le e^{-w^2/16}+e^{-w\sqrt L/2}.
\]
Indeed, $e^{-x}\le1-x+x^2/2$ for $x\ge0$, so
\[
 2^{1-\delta}-2+t\delta
 \le\delta^2-d\delta=-\delta^2,\qquad
 \log(hU^{1-t})\le-w\sqrt L+dL=-w\sqrt L/2 .
\]
Here $\delta^2 L=w^2/16$. Also $h\le U^\theta$ with $\theta<1$,
so $hX=o(XU)$. This argument for the total loss uses no frequency
estimate. The conditional means in \eqref{av} are stated for fixed
$h$. For growing $h$ we would also need relative control of the
frequencies.

\start{7}{Long runs and numerical results}
\fontsize{11.4}{16.0}\selectfont\setlength{\parskip}{4.6pt}
Let $R_-(X)$ be the greatest length $\ell$ of a run of strict falls starting at $n\ge4$ and ending at $n+\ell\le X$. Let $R_*(X)$ be the greatest $\ell$ for which every word of $\ell$ strict signs occurs under the same restrictions. Different words may have different starting indices. We take either maximum to be zero if no positive length qualifies.

\theo{prop1}{Proposition 1}We have
\begin{equation}\label{records}
 \liminf_{X\to\infty}\frac{L R_*(X)}{\sqrt U}\ge\sqrt{2\log 2},\qquad
 R_*(X)\le R_-(X)\le \frac{3U}{2L}+O\!\left(\frac{U\log L}{L^2}\right).
\end{equation}

\sub{Realising a prescribed word}
Erd\H{o}s and Mirsky \cit{mir}{13, Theorem V and \S11} used congruences to make many consecutive values of $\tau$ pairwise distinct. Lebowitz-Lockard and Vandehey \cit{llv}{22, Theorem 2} studied monotone runs of $\tau$ on consecutive integers. Erd\H{o}s, Pomerance and S\'{a}rk\"{o}zy \cit{epsfour}{23, Theorem 3} showed that for all sufficiently large $X$ there are $k>\sqrt{\log X}/(11\log\log X)$ consecutive integers up to $X$ on which $\omega$ is strictly increasing. Their proof assigns blocks of primes to consecutive positions by the Chinese remainder theorem. Here we prescribe each comparison of divisor counts three places apart. We can reuse ranks on the three paths, and the ratios must absorb both the coefficient $2$ and the parity term in \eqref{step}.

Fix $0<c<\sqrt{2\log 2}$ and let $s=\ell+3\le c\sqrt U/L$. Given a word, choose a linear extension separately for each path in \Sref{5}. Assign to vertex $j$ its rank $r_j$ within its path, starting at one. Ranks increase along arrows. Since we can reuse ranks on different paths,
\[
  \sum_{j=0}^{s-1}r_j=\sum_{i=0}^2\frac{b_i(b_i+1)}2
       =\frac{s^2}6+O(s).
\]
Put $B=\ce{3L/(2\log 2)}+3$. Assign to vertex $j$ a set of $Br_j$ primes in $(s,U]$, with the sets pairwise disjoint. The total number of primes needed is at most
\[
       \left(\frac{c^2}{4\log 2}+o(1)\right)\frac UL .
\]
The leading coefficient is less than $1/2$, so even the elementary bound $\pi(U)\ge(\log2+o(1))U/L$ supplies enough primes. Indeed, for $t=\fl{U/2}$,
\[
  \frac{4^t}{2t+1}\le\binom{2t}t\le(2t)^{\pi(2t)}.
\]
The left inequality follows by taking the largest binomial coefficient. For the right inequality, each power $p^a\le 2t$ contributes zero or one to the exponent of $p$ in the binomial coefficient. At most $s=o(U/L)$ primes are lost by imposing the lower cut-off.

Let $P_j$ be the product of the primes assigned to $j$ and $M=\prod_jP_j$. Then $\log M\le(c^2/(4\log2)+o(1))U$. The congruences $m\equiv-j\pmod{P_j}$ define one residue class modulo $M$. The number of its representatives in $[X/2,3X/4]$ is
\[
          H=X/(4M)+O(1)\gg_c X^{1/2+\eta_c}
\]
for some $\eta_c>0$.

\nextp{7b}{The remaining factors and the upper bound}
For each $j$ the integers $u_j=(m+j)/P_j\le X$ form an arithmetic progression of common difference $M/P_j$. If $p\mid P_i$ and $i\ne j$, then $m+j\equiv j-i\not\equiv0\pmod p$, since $p>s$. Thus $(u_j,M/P_j)=1$. The proportion of terms divisible by $d$ is zero if $(d,M/P_j)>1$ and at most $1/d+1/H$ otherwise. Pairing complementary divisors gives
\[
 \frac1H\sum_m\tau(u_j)\le 2\sum_{d\le\sqrt X}(1/d+1/H)\ll U.
\]
Discarding the $m$ for which any $\tau(u_j)>U^{3/2}$ costs a proportion $O(s/\sqrt U)=O_c(1/L)$. For the remaining $m$ we have
\[
        2^{Br_j}\le\tau(m+j)\le 2^{Br_j}U^{3/2}.
\]
The upper bound uses $\tau(ab)\le\tau(a)\tau(b)$, so $u_j$ and $P_j$ may have common factors. Along each arrow the ratio is at least $2^B/U^{3/2}\ge8$, and the minimum is at least $8U^{3/2}$. By \eqref{step} these inequalities enforce all the signs even after the parity correction. With $n=m+1$ we have $n+\ell\le X$ for large $X$. Take $s=\fl{c\sqrt U/L}$ and then let $c$ increase to $\sqrt{2\log2}$. This proves the lower bound. The threshold for $X$ depends on $c$ and works for all words of this length. We can choose $m$ afresh for each word.

\sub{Forced growth along one path}
Suppose $\ell$ consecutive falls start at $n$. The initial values give $n\ge14$. Take the $k=\ce{\ell/3}$ steps at $i=n+3(j-1)$, $1\le j\le k$. With $a=\tau(i-1)$ and $d=\tau(i+2)$, \eqref{step} implies
\[
      d\ge 2a+1-4\ep_i,\qquad d-4\ge 2(a-4)+1.
\]
For even $i$ we have $a\ge2$. For odd $i$, the integer $i-1$ is even and greater than four, so $a\ge4$. In both cases $d\ge5$. The value of $d$ at one step is the value of $a$ at the next step on this path. Since $3k\le\ell+2$, the integers $t_j=n+3(j-1)+2$ satisfy $t_j\le n+\ell+1\le X+1$. Induction gives $\tau(t_j)\ge4+2^{j-1}$.

Set $D=\fl{U/L^2}$ and $Z=U^2/L^6$. If $k<D$, the bound $\ell\le3k<3D$ suffices. Otherwise, among the last $D$ integers $t_j$, at most $D/p+1$ are divisible by a given prime $p\ne3$. For $p=3$ use the bound $D$. Each exponent $e$ is $O(U)$, whence
\[
 \frac1D\sum_{k-D<j\le k}\ \sum_{\substack{p^e\parallel t_j\\p\le Z,\,e\ge1}}\log(e+1)
 \ll L(1+\log Z+Z/D)\ll U/L^2 .
\]
Choose a $j$ in this interval for which the contribution of the small primes is at most the average. The sum of the remaining exponents is at most $(U+1)/\log Z$. Hence
\[
 (k-D)\log 2\le\log\tau(t_j)\le
      \frac{(U+1)\log 2}{2L-6\log L}+O(U/L^2).
\]
Expanding the right-hand side and using $\ell\le3k$ gives the upper bound. Finally, the word consisting entirely of minus signs gives $R_*\le R_-$.\fin

\nextp{7c}{First occurrences of runs of falls}
\fontsize{11.55}{16.4}\selectfont\setlength{\parskip}{5pt}
A direct computation using \eqref{step} covers all integer starting indices from $4$ to $X_0=50\,000\,000\,000$. A block of $\ell+3$ consecutive divisor counts starting with $\tau(n-1)$ suffices to test a window of $\ell$ falls. The last two columns of \go{tab:3}{Table~3} give the values of $D_5$ at the endpoints of the~first~window.
\tnote{3}{First starting index and number of windows of each length with
$4\le n\le X_0$. Windows may overlap and may end beyond $X_0$.
For $R_-(X_0)$ the endpoint must also be at most $X_0$.}
\tableft
\setlength{\tabcolsep}{3.7pt}\renewcommand{\arraystretch}{1.32}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
$\ell$ & First $n$ & Windows & $D_5(n)$ & $D_5(n+\ell)$\\\midrule
1 & $14$ & $15\,965\,693\,724$ & $18$ & $16$\\
2 & $382$ & $2\,876\,613\,630$ & $3\,126$ & $3\,102$\\
3 & $1\,822$ & $776\,330\,213$ & $20\,624$ & $20\,580$\\
4 & $102\,482$ & $24\,303\,892$ & $1\,986\,468$ & $1\,986\,436$\\
5 & $323\,914$ & $2\,224\,405$ & $7\,024\,202$ & $7\,024\,150$\\
6 & $10\,649\,018$ & $72\,865$ & $305\,315\,990$ & $305\,315\,838$\\
7 & $21\,136\,602$ & $1\,949$ & $634\,983\,414$ & $634\,983\,258$\\
8 & $46\,339\,166\,722$ & $1$ & $2\,105\,066\,445\,426$ & $2\,105\,066\,445\,182$\\
9 & --- & 0 & --- & ---\\\bottomrule
\end{tabular*}\tabend
The unique window of length eight ends at $46\,339\,166\,730<X_0$, and there are no runs of length nine. Thus $R_-(X_0)=8$ even with the endpoint restriction in \go{prop1}{Proposition~1}. The divisor counts for the first window of length eight are
\[
     4,\ 4,\ 2,\ 12,\ 6,\ 8,\ 24,\ 32,\ 16,\ 128,\ 64.
\]
By \eqref{step} the eight successive changes in $D_5$ are
\[
              -8,\ -4,\ -8,\ -8,\ -40,\ -8,\ -160,\ -8 .
\]
The total loss is $244$. The limiting density in \eqref{mono} is $1/3456$. Substituting this limit for the actual frequency at $X_0$ would give more than fourteen million windows.

\sub{Computation and checks}
The full scan (\texttt{sweep.cpp}) used a segmented sieve for prime powers. Each block covered up to $131\,072$ starts and included enough terms on the right to complete every window. The program summed \eqref{step} for $h=1,2,3,4,6,9$, accumulating gains and losses separately in integer arithmetic. It checked all $90$ instances of \eqref{tele} at the $15$ cut-offs using \eqref{six} and the hyperbola formula for $T$.

A separate check of the endpoint values (\texttt{audit.py}) used \eqref{mark}, grouping the terms $\fl{x/d}$ over intervals of constant quotient. A second sieve (\texttt{recount.cpp}) counted complementary divisor pairs and computed $D_5$ itself from \eqref{six} for $4\le n\le10^8$, for $|n-46\,339\,166\,722|\le500\,000$ and for the last million starts. The full scan establishes the first occurrences over the entire range.

We also checked the degrees in $G_n$ by counting common predecessors in Young's lattice for $1\le n\le42$ and by comparing every pair of diagrams directly for $n\le16$ (\texttt{check\_degrees.py}).

\nextp{7d}{Observed frequencies and conditional means}\pagetitle{Numerical results and concluding remarks}
\fontsize{11.35}{15.6}\selectfont\setlength{\parskip}{4.4pt}
At $X=X_0$ and $h=1$ the computation gives $30\,321\,659\,134$ strict rises, $15\,965\,693\,724$ strict falls and $3\,712\,647\,139$ ties. The total gain and total loss are
\[
      P_1=3\,383\,732\,030\,014,\qquad N_1=1\,104\,760\,012\,614.
\]
The mean rise and the mean size of a fall, rounded to six decimal places, are $111.594554$ and $69.195867$, respectively. For comparison, the leading terms $8\log X_0$ and $4\log X_0$
in \eqref{av} are approximately $197.1$ and $98.5$, respectively.
\fig{observations}{\term{Figure 4.} Unit steps. The left panel shows $v_1/(X-3)$, with ties included in the denominator. The right panel shows $\overline V_1^+/\overline V_1^-$. The horizontal
coordinate is $\log_{10} X$. Dashed lines show the limits.
Line segments join the 15 observations. In each panel the open
circle marks $X_0$.}
The ratio decreases at every cut-off, reaching $1.612734396$ to nine decimal places. How can its limit be two? In the exact factorisation
\[
   \frac{\overline V_1^+}{\overline V_1^-}
            =\frac{P_1}{N_1}\,\frac{v_1}{u_1}
\]
the two factors at the last cut-off are about $3.063$ and $0.527$. Over the 15 cut-offs the first factor decreases strictly while the second increases strictly. Their limits are $2$ and $1$, respectively. Neither \go{thm2}{Theorem~2} nor \go{thm3}{Theorem~3} implies monotonicity of the ratio. Even at $X_0$, $\log\log X_0$ is only about $3.20$. The constants in \pTwo\ have not been evaluated, so these estimates give no numerical error bound here.

\vspace{2pt}
\heading{8}{Concluding remarks}
For a fixed step, the limiting frequency of each strict sign depends on how many shifts carry that sign in \eqref{cancel}. The leading term for the total size of those changes depends on the sum of their weights. Three questions remain.

\lead{The first correction.} Does $\sqrt L\,(v_1/(\fl X-3)-1/2)$ have a limit? Sharpness of the error bound for the general class of forms does not settle this question for \eqref{step}.

\lead{Growing steps.} How far can $h=h(X)$ grow while $v_h\sim qX/(h+q)$ remains valid? A small absolute error in the frequency alone may be insufficient.

\lead{Extreme lengths.} What is the order of growth of $R_-(X)$? In particular, can we narrow the gap in \eqref{records} by using the constraints on all three paths simultaneously?

\clearpage\body
\pdfbookmark[1]{Appendix. Error bounds for the permutation model}{app}
\pagetitle{Appendix\quad Error bounds for the permutation model}
{\sffamily\bfseries\color{sea}\fontsize{10.2}{13}\selectfont APPENDIX\par}
{\sffamily\bfseries\color{ink}\fontsize{18.1}{21.5}\selectfont Error bounds for the permutation model\par}
\renewcommand{\theequation}{A.\arabic{equation}}
\renewcommand{\theHequation}{app.\arabic{equation}}\setcounter{equation}{0}
\theo{prop2}{Proposition 2}Fix an integer $s\ge1$, distinct non-negative integer shifts $\mathbf a=(a_1,\ldots,a_s)$ and a constant $B\ge1$. Consider an arbitrary finite family of real forms
\[
           F_\nu(m)=\sum_{i=1}^s c_{\nu i}\tau(m+a_i)+b_\nu(m)
\]
whose coefficients are constant in $m$. Each support $S_\nu=\{i:c_{\nu i}\ne0\}$ is non-empty. After dividing each form, including $b_\nu(m)$, by the smallest absolute value of a non-zero coefficient in that form, assume that
\[
 1\le |c_{\nu i}|\le B\quad(i\in S_\nu),\qquad |b_\nu(m)|\le B.
\]
As in \Sref{4}, take $m$ uniformly from $\{3,\ldots,N\}$. In the permutation model choose one uniformly random ordering of the indices for the entire family. Assign to each form the sign of the coefficient at the last index of $S_\nu$ in this ordering. For every set $\mathcal A$ of sign vectors,
\begin{equation}\label{qrate}
 \left|\Prob\{(\sgn F_\nu)_\nu\in\mathcal A\}
            -\Prob_{\rm perm}(\mathcal A)\right|\ll_{s,\mathbf a,B} L^{-1/2}.
\end{equation}
The number of forms, the coefficients, the additive terms and $\mathcal A$ may all depend on $X$. The event is specified before $m$ is drawn. Zero signs are allowed in the arithmetic experiment. The implied constant is uniform over all such families and events.

\pdfbookmark[2]{A.1 Blocks of primes}{seca1}
\sub{\target{a1}A.1\quad Blocks of primes}
\pf We compare counts of prime divisors with a model in which the primes act independently. The Brun--Hooley sieve uses blocks of primes with different truncation orders \cit{ford}{14, \S1, (2)--(3)}. For Kubilius models of sieve-theoretic sequences see \cit{gor}{15, Theorem 2.3}. Here we retain the index of the shift hit by each prime. We first estimate the discrepancy on a single hyperplane. This lets us exploit the fact that adding marks changes a comparison only near its boundary. We then restore prime powers by estimating their contribution at each integer value of a difference.

Set $P_0=1+\max(4,s,\max_i a_i)$ and
\[
 r_0=16,\quad z_r=X^{2^{-r}},\quad K_r=\ce{2^{r/2}},\quad
 K_*=\ce{64sL},\quad J=\ce{\lgt(8K_*)}.
\]
Take $X$ large enough that $J>r_0$. At level $r_0\le r\le J$ let $\mathcal P_r$ consist of the primes $P_0<p\le z_r$, omitting at most two primes chosen in advance. Use the same exclusion list at every level. We call the primes in $\mathcal P_r$ active. Allow $m$ to be uniform on the integers in $[3,N]$ in a single residue class modulo $d$, where $d$ is coprime to every active prime and
\begin{equation}\label{budget}
 d\le X^{\gamma_r},\qquad \gamma_r=\frac1{16}+\sum_{j=r_0}^{r-1}K_j2^{-j}<\frac18 .
\end{equation}
Indeed, $\sum_{j\ge16}(2^{-j/2}+2^{-j})=2^{-8}/(1-2^{-1/2})+2^{-15}<1/16$.

An active prime $p$ contributes the mark $(p,i)$ if $p\mid m+a_i$. It contributes at most one mark since $p>|a_i-a_j|$ for $i\ne j$. In the model each prime independently chooses index $i$ with probability $1/p$ for each $i$, or no mark with probability $1-s/p$. Let $C_r$ and $Y_r$ be the vectors of counts by index in the arithmetic experiment and the model, respectively.

\apphead{2}{Conditioning and the final truncation}
\fontsize{11.35}{15.6}\selectfont\setlength{\parskip}{4.4pt}
Mertens' formula gives $\lambda_r=\sum_{p\in\mathcal P_r}1/p=L+O_{s,\mathbf a}(\log L)$ uniformly in $r$, since $J=O_s(\log L)$ and $8K_*\le2^J<16K_*$. For $u\ne v$ the characteristic function of $Y_{r,u}-Y_{r,v}$ satisfies
\[
 \prod_{p\in\mathcal P_r}\left(1-\frac{2(1-\cos t)}p\right)
 \le \exp(-4\lambda_rt^2/\pi^2),\qquad |t|\le\pi .
\]
All factors are positive since $p>4$. Fourier inversion on the integers gives
\begin{equation}\label{atom}
 \sup_{b\in\Z}\Prob(Y_{r,u}-Y_{r,v}=b)\ll L^{-1/2}.
\end{equation}
For $r<J$ let $\mathcal B_r$ be the block of active primes in $(z_{r+1},z_r]$. Since $\log z_r/\log z_{r+1}=2$, we have $\mu_r=s\sum_{p\in\mathcal B_r}1/p\le M_s$ for some constant $M_s\ge1$.

Let $S$ be the set of marks in this block. For a compatible set $I$ of $k\le K_r$ marks, all with distinct primes, write $Q=\prod_{(p,i)\in I}p$ and $\rho_I=1/Q$. In the arithmetic experiment the condition $I\subseteq S$ selects a single residue class modulo $dQ$ by the Chinese remainder theorem. Other marks are allowed. Specifying the exact set $S=I$ would also exclude residue classes. By \eqref{budget},
\[
 dQ\le X^{\gamma_r+K_r2^{-r}}=X^{\gamma_{r+1}},\qquad
 \Prob(I\subseteq S)=\rho_I+O(X^{-7/8})\le2\rho_I.
\]
Indeed, in a progression of length $H\asymp X/d$ the count differs from $H/Q$ by at most one, and $Q\le X^{1/8}$. All primes dividing $Q$ cease to be active, so the new class is admissible at level $r+1$. In the model the inclusion has probability $\rho_I$ and leaves the law of $Y_{r+1}$ unchanged. We may ignore incompatible sets. Expanding $\mu_r^k$ gives $\sum_{|I|=k}\rho_I\le\mu_r^k/k!$.

\sub{The last level}
For any function $g$ on sets of marks with $|g|\le1$, M\"obius inversion gives
\[
 g_I=\sum_{H\subseteq I}(-1)^{|I|-|H|}g(H),
 \qquad g(S)=\sum_{I\subseteq S}g_I,\qquad |g_I|\le2^{|I|}.
\]
Put $t=|S|$. Truncation at $|I|<K$ is exact if $t<K$. For $t\ge K$,
apply the triangle inequality to $g(S)$ and the retained sum. This gives
\begin{equation}\label{tail}
 \left|g(S)-\sum_{\substack{I\subseteq S\\ |I|<K}}g_I\right|
 \le 1+\sum_{j=0}^{K-1}2^j\binom tj
 \le 2\cdot3^K\binom tK .
\end{equation}
Indeed, for $0\le j\le K$,
$\binom tj\binom{t-j}{K-j}=\binom tK\binom Kj$,
and $\sum_{j=0}^K 2^j\binom Kj=3^K$.
At level $J$ take all active primes and $K=K_*$. For $k\le K$ we again have $Q\le X^{1/8}$ and now $dQ\le X^{1/4}$. There is no further conditioning step, so an error $O(d/X)$ in the inclusion probability suffices. Expanding $\binom tK$ over inclusions bounds its expectation by $2(s\lambda_J)^K/K!$ in the arithmetic experiment and by $(s\lambda_J)^K/K!$ in the model. Summing the counting errors and applying \eqref{tail} to both tails bounds the difference of the two expectations of $g$ by
\[
 \ll K(3sz_J)^K X^{-7/8}+\frac{(3s\lambda_J)^K}{K!}\ll_s e^{-cL}.
\]
Here $z_J^K\le X^{1/8}$, $K=O_s(L)$, $K!\ge(K/e)^K$ and $3es\lambda_J/K<1/2$. Taking indicators gives the same bound for the total variation distance, the supremum of the absolute difference in probabilities over all events.

\apphead{3}{Local discrepancy and two remainders}
\fontsize{11.35}{15.6}\selectfont\setlength{\parskip}{4.4pt}
For $s\ge2$ let $\Delta_r$ be the supremum of
\[
         |\E f(C_r)-\E f(Y_r)|
\]
over admissible residue classes, exclusion lists and functions $f$ on $\Z^s$ with $|f|\le1$ supported on a single hyperplane $x_u-x_v=b$, where $u\ne v$ and $b\in\Z$ are arbitrary. The values on this hyperplane are otherwise unrestricted. Applying the last-level estimate in \go{a2}{A.2} to $g(S)=f(v(S))$, where $v(S)$ counts marks by index, gives $\Delta_J\ll_s e^{-cL}$. Partitioning the support into disjoint pieces gives a bound $H\Delta_r$ for a union of $H$ such hyperplanes. By \eqref{atom} each hyperplane has arithmetic probability at most $C/\sqrt L+\Delta_r$.

Fix $r<J$ and put $K=K_r$, $\mu=\mu_r$. Write $v(S)$ for the vector of counts of the marks in $S$ from block $\mathcal B_r$. Apply the expansion in \go{a2}{A.2} to $g(S)=f(x+v(S))$, with $x=C_{r+1}$ or $Y_{r+1}$. Its coefficients are
\[
 f_I(x)=\sum_{H\subseteq I}(-1)^{|I|-|H|}f(x+v(H)).
\]
For $k=|I|<K$ compare the expectations of $\ind{I\subseteq S}f_I(x)$. Conditional on the inclusion, each of the $2^k$ translates is supported on one hyperplane. Write $p_I$ for the arithmetic inclusion probability, $E_I$ for the corresponding conditional expectation of $f_I(C_{r+1})$, and $E_I^*=\E f_I(Y_{r+1})$. Then
\[
 |p_IE_I-\rho_I E_I^*|\le |p_I-\rho_I|\,|E_I|+\rho_I|E_I-E_I^*|
 \le 2^k\rho_I\Delta_{r+1}+O(2^kX^{-7/8}).
\]
Summing over all $k<K$ gives at most
\begin{equation}\label{small}
       e^{2M_s}\Delta_{r+1}+O_s(X^{-1/2}).
\end{equation}
Indeed, summing the weights uses $\sum_{k\ge0}(2\mu)^k/k!=e^{2\mu}$, and $K(2sz_r)^K\le X^{1/8+o(1)}$ since $K=O_s(\sqrt L)$ and $K2^{-r}<1/8$.

\sub{The arithmetic remainder}
If the remainder is non-zero, some $f(x+v(H))$ with $H\subseteq S$ is non-zero. Thus $|x_u-x_v-b|\le t=|S|$. Each of the $s$ arguments is at most $2X$ and has at most $\log(2X)/\log z_{r+1}$ prime divisors above $z_{r+1}$. Hence $t\le R_r=4s\,2^r$. First enlarge the strip to radius $R_r$, then expand $\binom tK$ in \eqref{tail} over sets $I$ of size $K$. Conditioning on inclusion as in \go{a2}{A.2} and counting the integer levels bounds the expected absolute remainder by
\[
 4\cdot3^K\frac{\mu^K}{K!}(2R_r+1)\bigl(C/\sqrt L+\Delta_{r+1}\bigr).
\]

\sub{The model remainder}
Here we fix the entire set $S$. The remaining primes are independent of $S$, so by \eqref{atom} the conditional probability of the strip is at most $(2t+1)C/\sqrt L$. We need no deterministic bound on $t$. The identity $t\binom tK=K\binom tK+(K+1)\binom t{K+1}$ gives
\[
  \E\left[(1+t)\binom tK\right]\le(1+K+\mu)\frac{\mu^K}{K!}.
\]
By \eqref{tail} and $2t+1\le 2(1+t)$ the expected absolute remainder in the model is at most
\[
 4\cdot 3^K\frac{\mu^K}{K!}(1+K+\mu)\frac{C}{\sqrt L}.
\]

\apphead{4}{Summing the local discrepancies}
\fontsize{11.35}{15.6}\selectfont\setlength{\parskip}{4.4pt}
For a sufficiently large $C_s$ put
\[
 \eta_r=C_s(1+R_r+K_r+M_s)\frac{(3M_s)^{K_r}}{K_r!}.
\]
Since $K!\ge(K/e)^K$, we have $\eta_r\ll_s\exp(-c\,2^{r/2})$, absorbing finitely many initial terms into the implied constant. Set $K=K_r$, $\mu=\mu_r$, $R=R_r$ and $A=4(3\mu)^K/K!$. In $A$, one factor of two comes from \eqref{tail}, the other from $p_I\le2\rho_I$ or $2t+1\le2(1+t)$. Adding both remainders in \go{a3}{A.3} to \eqref{small} gives
\[
 \Delta_r\le
 \bigl(e^{2M_s}+A(2R+1)\bigr)\Delta_{r+1}
 +\frac{CA(2R+K+\mu+2)}{\sqrt L}+O_s(X^{-1/2}).
\]
Since $\mu\le M_s$, we may choose $C_s$ so that $A(2R+1)\le A(2R+K+\mu+2)\le\eta_r$. Thus
\begin{equation}\label{rec}
   \Delta_r\le B_s\Delta_{r+1}
      +O_{s,\mathbf a}(\eta_r/\sqrt L+X^{-1/2}),
\end{equation}
where $B_s=e^{2M_s}+1+\sup_{r\ge r_0}\eta_r$, with $1$ added for convenience. Iterating yields
\[
 \Delta_r\le B_s^{J-r}\Delta_J+
 C_{s,\mathbf a}\sum_{j=0}^{J-r-1} B_s^j
 \bigl(\eta_{r+j}/\sqrt L+X^{-1/2}\bigr).
\]
Here $B_s^J$ is at most a fixed power of $L$, and
\[
 \sum_{j\ge0}B_s^j\eta_{r+j}\ll_s\exp(-c'2^{r/2}).
\]
The last estimate follows from $2^{(r+j)/2}\ge(2^{r/2}+2^{j/2})/2$. As $2^{J/2}=O_s(\sqrt L)$, even at $r=J$ we can absorb $J B_s^J(e^{-cL}+X^{-1/2})$ into the bound below. Consequently
\begin{equation}\label{decay}
   \Delta_r\ll_{s,\mathbf a} e^{-c'2^{r/2}}/\sqrt L,\qquad
   \sum_{r=r_0}^{J}\Delta_r\ll_{s,\mathbf a}L^{-1/2}.
\end{equation}

\sub{Events defined by comparisons}
Define $\orderr_r$ by the same supremum over classes and exclusion lists, now taking $f$ to be any Boolean function of at most $s^2$ comparisons $x_i-x_j>u$, $i\ne j$. The thresholds are real and may depend on $X$. Initially $x\in\Z^s$. At threshold zero the $s(s-1)$ directed comparisons detect ties and determine the order under any fixed rule for breaking them.

In \go{a3}{A.3} the empty set contributes $f(x)$ with probability one, so $\orderr_{r+1}$ enters with coefficient one. For $k=|I|\ge1$ the alternating signs sum to zero. Replace each $f(x+v(H))$ in $f_I(x)$ by $f(x+v(H))-f(x)$. This difference can be non-zero only within $k$ of a comparison threshold, on a union of at most $s^2(2k+1)$ integer hyperplanes. For $0<k<K$, the analogue of \eqref{small} is therefore
\[
 \ll_s\Delta_{r+1}\sum_{k\ge1}
          \frac{(k+1)(2M_s)^k}{k!}+O_s(X^{-1/2}).
\]
Outside the strips of radius $t$ all values equal $f(x)$, so the remainder vanishes. Both bounds in \go{a3}{A.3} apply with an extra factor of at most $s^2$. Thus
\[
 \orderr_r\le\orderr_{r+1}
       +O_{s,\mathbf a}(\Delta_{r+1}+\eta_r/\sqrt L+X^{-1/2}).
\]
Summing and using \eqref{decay} and \go{a2}{A.2} gives $\orderr_{r_0}\ll_{s,\mathbf a}L^{-1/2}$ for all such Boolean functions, in particular for any set of orders.

\apphead{5}{From prime counts to divisor counts}
Return to $d=1$ with no exclusions. Write $C=C_{r_0}$, $Y=Y_{r_0}$ and $R_i=R(m+a_i)$ as in \eqref{res}. Outside the active set, each argument has at most $\pi(P_0)$ small prime divisors and at most $2^{r_0+1}$ large ones. Thus, with $B_0=\pi(P_0)+2^{r_0+1}$,
\[
                        0\le Z_i-C_i\le B_0+R_i.
\]
For $u\ne v$ put $G_b=\{C_u-C_v=b\}$. We claim that, uniformly in $b\in\Z$ and $i$,
\begin{equation}\label{weighted}
                \E[(1+R_i^2)\ind{G_b}]\ll_{s,\mathbf a}L^{-1/2}.
\end{equation}
For the contribution of $1$ this follows from \eqref{atom} and \eqref{decay}. In the expansion of $R_i^2$, each ordered pair of prime powers $p^e,q^f$ with $e,f\ge2$ requires $d=\operatorname{lcm}(p^e,q^f)$ to divide $m+a_i$. The sum of $d^{-3/4}$ over these pairs converges. For $p\ne q$ we can use the square of $\sum_p\sum_{e\ge2}p^{-3e/4}$. For $p=q$ at most $2j$ pairs of exponents have $\max(e,f)=j$, giving a contribution at most $\sum_p\sum_{j\ge2}2j p^{-3j/4}<\infty$.

The proportion of multiples is at most $(N+a_i)/((N-2)d)\le2/d$ for large $X$. For $d>X^{1/16}$ we have $d^{-1}\le X^{-1/64}d^{-3/4}$, so these moduli contribute $O(X^{-1/64})$.

For $d\le X^{1/16}$ fix the residue class $m\equiv-a_i\pmod d$. Remove from the active set all primes dividing $d$, at most two primes. Each removed prime already contributes one mark at $i$ and none elsewhere. The resulting progression is admissible at level $r_0$, and $G_b$ becomes a single translated hyperplane. Its conditional probability is $\ll_{s,\mathbf a}L^{-1/2}$ by \eqref{atom} and \eqref{decay}. Multiplying by $2/d$ and summing proves \eqref{weighted}. We have bounded the contribution on $G_b$ without dividing by its probability.

\sub{Real thresholds}
If the comparisons $Z_u-Z_v>t$ and $C_u-C_v>t$ disagree on $G_b$, then $|b-t|\le2B_0+R_u+R_v$. By \eqref{weighted} the probability of disagreement is bounded by
\[
 \sum_{b\in\Z}\frac{\E[(1+2B_0+R_u+R_v)^2\ind{G_b}]}{(1+|b-t|)^2}
       \ll_{s,\mathbf a}L^{-1/2}
\]
uniformly in $t\in\R$. Indeed, each layer $j\le|b-t|<j+1$, $j=0,1,\ldots$, contains at most two integers $b$, and $(1+2B_0+R_u+R_v)^2\ll_{\mathbf a,s}1+R_u^2+R_v^2$. Summing over the list of comparisons and using \go{a4}{A.4}, we obtain for every Boolean function $f$ of the comparisons allowed there
\begin{equation}\label{threshold}
           |\E f(Z)-\E f(Y)|\ll_{s,\mathbf a} L^{-1/2}.
\end{equation}
In particular, for fixed $D\ge0$, the probability of $|Z_u-Z_v|\le D$ is $O_{s,\mathbf a,D}(L^{-1/2})$, by two strict comparisons and \eqref{atom}. The joint estimate \eqref{weighted} is crucial here. A single cut-off for all the corrections, growing with $L$, would widen the strip of possible disagreement by the same factor. Summing over $b$ avoids that loss.

\apphead{6}{Signs of forms and the scope of the estimate}
\fontsize{11.35}{15.6}\selectfont\setlength{\parskip}{4.4pt}
Each $Y_{J,i}$ has mean $\lambda_J\sim L$ and variance at most $\lambda_J$. Chebyshev's inequality, a union bound over $i$ and the total variation estimate in \go{a2}{A.2} give $\min_i Z_i\ge\min_i C_{J,i}\ge L/2$ except with probability $O_{s,\mathbf a}(1/L)$. For $s=1$ this proves \eqref{qrate}, since the sole divisor count dominates every additive term for large $X$.

Suppose $s\ge2$ and set $D=\ce{\log_2(4sB)}+1$. For the entire family use the single exceptional set
\[
 \mathcal B=\{\min_i C_{J,i}<L/2\}
       \quad\cup\quad\bigcup_{1\le i<j\le s}\{|Z_i-Z_j|\le D\}.
\]
By \go{a5}{A.5} and the preceding bound, $\Prob(\mathcal B)\ll_{s,\mathbf a,B}L^{-1/2}$, independently of the forms. Write $t_i=\tau(m+a_i)$. Outside $\mathcal B$, order the indices by increasing $Z_i$. In each form let $j$ be the last index of its support. Then
\[
 \frac{\sum_{i\ne j}|c_{\nu i}|\,t_i+|b_\nu(m)|}{|c_{\nu j}|\,t_j}\le sB2^{-D}+B2^{-L/2}<1
\]
for large $X$. Thus the last term determines every sign simultaneously. A zero sign can occur only on $\mathcal B$.

Let $\mathcal T$ be the set of permutations giving a sign vector in $\mathcal A$ under the model. Let $f$ indicate that the order belongs to $\mathcal T$, placing the smaller index first in a tie. Then
\[
 \begin{aligned}
 \big|\Prob\{(\sgn F_\nu)_\nu\in\mathcal A\}-|\mathcal T|/s!\big|
 \le{}&\Prob(\mathcal B)+|\E f(Z)-\E f(Y)|\\
 &+\big|\E f(Y)-|\mathcal T|/s!\big|.
 \end{aligned}
\]
We have bounded the first term. Estimate \eqref{threshold} applies to the second with $s(s-1)$ comparisons. By symmetry all strict orders of $Y$ are equally likely, so the last term is bounded by the tie probability $O_s(L^{-1/2})$ from \eqref{atom}. This proves \eqref{qrate} without summing over forms.\fin

\sub{Comparison with earlier estimates}
Gorodetsky \cit{gor}{15, (2.5)} models divisibility indicators for polynomial values. For $\prod_i(m+a_i)$ a single indicator loses the identity of the factor hit by $p$. At $y=z_{r_0}$ the ratio $\log X/\log y$ is constant, so one term in that bound does not tend to zero. Here we retain the marks and localise the error near comparison boundaries.

In one dimension the rate $O(L^{-1/2})$ in the classical Erd\H{o}s--Kac theorem goes back to R\'enyi and Tur\'an (see \cit{and}{20, p.~2}). For an application of a theorem of Barban and Vinogradov to $|\omega(n+1)-\omega(n)|$, see Erd\H{o}s, Pomerance and S\'{a}rk\"{o}zy \cit{epstwo}{25, p.~252}.

Mangerel \cit{mang}{16, Theorems 1.7 and 2.3} bounds the error in a bivariate normal approximation for $\omega$ on rectangles under sieving hypotheses. In \eqref{threshold} the boundaries are given by differences of coordinates. Erd\H{o}s, Pomerance and S\'{a}rk\"{o}zy \cit{eps}{17, Theorem 2.1 and remarks} bound the frequency of equal consecutive values of $\omega$ and explain in the remarks how the argument extends to $\tau$. Tenenbaum \cit{ten}{18, Theorem 1} gives upper bounds for joint local frequencies. Comparing order probabilities also requires control of the mass on either side of a boundary.

For consecutive arguments Tao and Ter\"av\"ainen \cit{tao}{19, Theorem 1.7} obtain asymptotic formulae for equal values of $\omega$, $\Omega$ and $\tau$. Andreevski \cit{and}{20, Theorem 1.1} gives a joint local limit theorem for any pair of functions chosen from $\omega$ and $\Omega$. Both results restrict $X$ to a set of logarithmic density one. Estimate \eqref{threshold} holds for all large $X$, with an error bound of the same order as one central point mass in the model difference.

\apphead{7}{Why the bound on the coefficients matters}
\fontsize{11.35}{15.6}\selectfont\setlength{\parskip}{4.4pt}
Let $s=2$, fix $A>0$ and take $F=\tau(m+a_1)-L^A\tau(m+a_2)$. With $t=A\log L/\log2$, the event $F>0$ is precisely $Z_1-Z_2>t$. Hence \eqref{threshold} gives
\[
    \Prob(F>0)=\Prob(Y_1-Y_2>t)+O_{\mathbf a}(L^{-1/2}).
\]
Since $r_0=16$ is fixed, Mertens' formula gives
$\lambda_{r_0}=\log\log z_{r_0}+O_{\mathbf a}(1)
=L-r_0\log 2+O_{\mathbf a}(1)=L+O_{\mathbf a}(1)$. Write $W=Y_1-Y_2$ and let $\phi(u)$ be its characteristic function. Each active prime contributes $1$ or $-1$ with probability $1/p$ each and zero otherwise, so $\operatorname{Var} W=2\lambda_{r_0}$. Put $x_p=2(1-\cos u)/p$. For sufficiently small $|u|$ we have $x_p=u^2/p+O(u^4/p)$ and $\log(1-x_p)=-x_p+O(x_p^2)$ uniformly in $p$. Since $\sum_p p^{-2}<\infty$,
\[
 \log\phi(u)=-\lambda_{r_0}u^2+O(Lu^4),\qquad
 |\phi(u)-e^{-Lu^2}|\ll_{\mathbf a}(u^2+Lu^4)e^{-cLu^2}.
\]
For the second bound use the mean value theorem, since both exponents are at most $-cLu^2$ by \go{a2}{A.2}. Elsewhere on $[-\pi,\pi]$ both functions are exponentially small. Replacing $\phi(u)$ by $e^{-Lu^2}$ in Fourier inversion and extending the integral to $\R$ costs
\[
 \ll_{\mathbf a} e^{-c_1 L}+\int_{\R}(u^2+Lu^4)e^{-cLu^2}\,du
 \ll_{\mathbf a} L^{-3/2}.
\]
Here we used $v=\sqrt L\,u$. Since $|e^{-iku}|=1$, the error is uniform in $k\in\Z$. The Gaussian transform gives
\[
 \begin{aligned}
 \Prob(W=k)&=\frac{e^{-k^2/(4L)}}{2\sqrt{\pi L}}+O_{\mathbf a}(L^{-3/2})\\
 &=\frac{1}{2\sqrt{\pi L}}+O_{\mathbf a}\!\left(\frac{1+k^2}{L^{3/2}}\right).
 \end{aligned}
\]
The second line uses $0\le1-e^{-x}\le x$ for $x\ge0$. For $t\ge0$ the strict tail starts at $\fl t+1$. By symmetry we subtract from $1/2$ half the mass at zero and the masses at $1,\ldots,\fl t$, giving
\[
 \Prob(Y_1-Y_2>t)=\frac12-\frac{\fl t+1/2}{2\sqrt{\pi L}}+
 O_{\mathbf a}\!\left(\frac{1+t^3}{L^{3/2}}\right).
\]
For $t=A\log L/\log2$ the remainder is $o_{\mathbf a,A}(L^{-1/2})$. Replacing $\fl t+1/2$ by $t$ costs $O(L^{-1/2})$. Combining this with \eqref{threshold} gives
\begin{equation}\label{sharp}
 \Prob(F>0)=\frac12-\frac{A}{2\sqrt\pi\,\log 2}\frac{\log L}{\sqrt L}
             +O_{\mathbf a,A}(L^{-1/2}).
\end{equation}
The permutation model assigns probability $1/2$ to this event. A logarithmic loss is therefore unavoidable in general if weights as large as $L^A$ are allowed.

\sub{Sharpness for a fixed weight}
Let $C_{\mathbf a}/\sqrt L$ bound the error in \eqref{threshold} for $s=2$. Choose a fixed positive integer $t$ such that $(t+1/2)/(2\sqrt\pi)>C_{\mathbf a}+1$ and replace $L^A$ by $2^t$. The same model tail estimate gives
\[
 \frac12-\Prob\{\tau(m+a_1)>2^t\tau(m+a_2)\}
      \asymp_{\mathbf a,t} L^{-1/2}.
\]
For each fixed pair of distinct shifts the order in \eqref{qrate} is therefore attained for some fixed $B=2^t$ depending only on the shifts. This does not prove sharpness for every prescribed $B$. This argument gives no lower bound for the error in the frequency of falls in \eqref{step}. The local asymptotic formula for point probabilities applies only to the model difference.

\input{references}
\label{last}\end{document}

%% file: style.tex
\usepackage[a4paper,left=24mm,right=24mm,top=23.5mm,bottom=23.5mm,headheight=23pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,array,booktabs,graphicx,fancyhdr}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{bracehtipdownleft}{23DF}
\pdfglyphtounicode{bracehtipdownright}{23DF}
\pdfglyphtounicode{bracehtipupleft}{23DF}
\pdfglyphtounicode{bracehtipupright}{23DF}
\usepackage[table]{xcolor}
\definecolor{ink}{HTML}{152D44}
\definecolor{fg}{HTML}{172C3C}
\definecolor{sea}{HTML}{006961}
\definecolor{rust}{HTML}{A43F20}
\definecolor{grey}{HTML}{435D72}
\definecolor{soft}{HTML}{C1D0D6}
\definecolor{wash}{HTML}{EFF6F5}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=false]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{soft}\leaders\hrule height .5pt\hfill}}
\newcommand{\body}{\fontsize{11.55}{16.4}\selectfont\color{fg}%
 \setlength{\parindent}{0pt}\setlength{\parskip}{5pt}\rightskip=0pt\relax
 \setlength{\abovedisplayskip}{5.8pt}\setlength{\belowdisplayskip}{5.8pt}%
 \setlength{\abovedisplayshortskip}{3.5pt}\setlength{\belowdisplayshortskip}{4pt}}
\renewcommand{\arraystretch}{1.2}
\newcommand{\heading}[2]{\target{sec#1}\pdfbookmark[1]{#2}{s#1}\par
 {\sffamily\bfseries\color{ink}\fontsize{18.1}{21.5}\selectfont\textcolor{sea}{#1}\enspace #2\par}\nobreak\vspace{2pt}}
\newcommand{\start}[2]{\clearpage\body\renewcommand{\footname}{#1\quad #2}\heading{#1}{#2}}
\newcommand{\nextp}[2]{\clearpage\body\target{#1}\pdfbookmark[2]{#2}{sec#1}{\sffamily\bfseries\fontsize{16}{19}\selectfont\color{ink}#2\par}\nobreak\vspace{1.5pt}}
\newcommand{\sub}[1]{\par\vspace{3pt}{\sffamily\bfseries\fontsize{13.1}{15.5}\selectfont\color{sea}#1\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\textcolor{ink}{#1}}}
\newcommand{\thm}[1]{\par\vspace{3pt}{\color{sea}\bfseries #1}\enspace}
\newcommand{\target}[1]{\phantomsection\label{#1}}
\newcommand{\go}[2]{\hyperref[#1]{#2}}
\newcommand{\pf}{\par\textit{Proof.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)\par}
\newcommand{\fig}[2]{\par\medskip\target{fig:#1}\noindent\includegraphics[width=\linewidth]{figures/#1.pdf}\par\nobreak{\smallnote #2\par}\smallskip}
\newcommand{\smallnote}{\sffamily\color{grey}\fontsize{10}{13.1}\selectfont\raggedright}
\newcommand{\note}[1]{\par{\smallnote #1\par}}
\newcommand{\sh}{\sffamily\fontsize{10.35}{13.2}\selectfont}

\newcommand{\tabcap}[1]{\par\smallskip{\smallnote #1\par}\nobreak}
\newcommand{\tableft}{\par\begingroup\centering\sh\setlength{\parskip}{1pt}}
\newcommand{\tabend}{\par\endgroup\smallskip}
\newcommand{\term}[1]{\textsf{\textbf{\color{sea}#1}}}
\newcommand{\ep}{\varepsilon}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ce}[1]{\lceil #1\rceil}
\newcommand{\lgt}{\log_2}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\oeis}[1]{\href{https://oeis.org/A#1}{\textsf{A#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\textsf{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsf{doi:\detokenize{#1}}}}
\newcommand{\Upos}{\overline V_h^{+}}
\newcommand{\Uneg}{\overline V_h^{-}}
\newcommand{\llg}{\log\log}

\newcommand{\orderr}{\mathcal E}

\newcolumntype{Y}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\bibreff}[3]{\par\noindent\phantomsection\label{bib#1}\hangindent=24pt\hangafter=1\makebox[24pt][l]{\textcolor{sea}{\textbf{[#2]}}}#3\par}
\newcommand{\cit}[2]{\hyperref[bib#1]{\textcolor{sea}{[#2]}}}

\newcommand{\refbody}{\fontsize{10.25}{14.1}\selectfont\setlength{\parskip}{8.6pt}\raggedright}
\newcommand{\pref}[1]{\hyperref[#1]{\pageref*{#1}}}
\newcommand{\theo}[2]{\thm{\target{#1}#2.}}
\newcommand{\pagetitle}[1]{\renewcommand{\footname}{#1}}
\newcommand{\tnote}[2]{\tabcap{\target{tab:#1}\term{Table #1.} #2}}
\newcommand{\apphead}[2]{\nextp{a#1}{A.#1\texorpdfstring{\quad}{ }#2}}
\newcommand{\pTwo}{\go{prop2}{Proposition~2}}
\newcommand{\Sref}[1]{\go{sec#1}{\S#1}}

%% file: references.tex
\clearpage\body\pagetitle{References}
\pdfbookmark[1]{References}{bibliography}
{\sffamily\bfseries\fontsize{18}{21}\selectfont\color{ink}References\par}
\refbody\fontsize{10.5}{14.1}\selectfont\setlength{\parskip}{7.2pt}
\bibreff{loc}{1}{F. B. Lyudogovskiy. \emph{Local Morphology of the Partition Graph}. \arx{2603.18696v1}. Proposition 3.6, p.~6.}
\bibreff{land}{2}{F. B. Lyudogovskiy. \emph{The Degree Landscape of the Partition Graph: Maximal Degree, Extremal Vertices, and Spectra}. \arx{2603.24141v1}. Proposition 2.8, pp.~6--7. Problem 5.8, p.~29.}
\bibreff{ears}{3}{F. B. Lyudogovskiy. \emph{Boundary Framework, Rear Morphology, and Rectangular Ears in the Partition Graph}. \arx{2603.24824v1}. Proposition 3.3, pp.~6--7.}
\bibreff{prof}{4}{F. B. Lyudogovskiy. \emph{Degree theory of the partition graph: exact maxima, profiles, and fibres}. \arx{2603.27248v1}. Theorem 2.2, pp.~4--5.}
\bibreff{sup}{5}{F. B. Lyudogovskiy. \emph{Support and Support Jumps in the Partition Graph}. \arx{2604.11837v1}. Propositions 4.2 and 4.4, p.~6.}
\bibreff{hook}{6}{E. E. Anible, W. J. Keith. \href{https://math.colgate.edu/~integers/uproc2/uproc2.pdf}{Colored partitions and the hooklength formula: partition statistic identities}. \emph{Integers} \textbf{20A} (2020), \#A2. Theorem 5, pp.~13--14.}
\bibreff{keith}{7}{W. J. Keith. Partitions into a small number of part sizes. \emph{Int. J. Number Theory} \textbf{13} (2017), 229--241. \doi{10.1142/S1793042117500130}. \arx{1502.00366v4}, pp.~2--3, (1).}
\bibreff{dlmf}{8}{NIST Digital Library of Mathematical Functions. \href{https://dlmf.nist.gov/27.11}{\S27.11. Asymptotic Formulas: Partial Sums}. Equations \href{https://dlmf.nist.gov/27.11.E2}{27.11.2} and \href{https://dlmf.nist.gov/27.11.E8}{27.11.8}.}
\bibreff{tan}{9}{M. Tanaka. On the Number of Prime Factors of Integers. \emph{Japanese J. Math.} \textbf{25} (1955), 1--20. \doi{10.4099/jjm1924.25.0_1}. Theorem A, p.~1. Theorems 4 and 7 and accompanying remarks, pp.~18--19.}
\bibreff{els}{10}{D. El-Baz, D. Loughran, E. Sofos. Multivariate normal distribution for integral points on varieties. \emph{Trans. Amer. Math. Soc.} \textbf{375} (2022), 3089--3128. \doi{10.1090/tran/8545}. \arx{2001.10970v2}, Corollary 1.9, pp.~5--6.}
\bibreff{mac}{11}{D. Chebikin, R. Ehrenborg, P. Pylyavskyy, M. Readdy. Cyclotomic factors of the descent set polynomial. \emph{J. Combin. Theory Ser. A} \textbf{116} (2009), 247--264. \doi{10.1016/j.jcta.2008.05.011}. \arx{0705.2451v2}, Lemma 2.2, p.~3.}
\bibreff{ht}{12}{R. R. Hall, G. Tenenbaum. On the local behaviour of some arithmetical functions. \emph{Acta Arith.} \textbf{43} (1984), 375--390. \doi{10.4064/aa-43-4-375-390}. Theorem 1, p.~376. Lemmas 2 and 3, pp.~377--379.}
\bibreff{mir}{13}{P. Erd\H{o}s, L. Mirsky. The distribution of values of the divisor function $d(n)$. \emph{Proc. London Math. Soc.} (3) \textbf{2} (1952), 257--271. \doi{10.1112/plms/s3-2.1.257}. Theorem V, p.~258. \S11, pp.~269--270.}
\bibreff{ford}{14}{K. Ford, H. Halberstam. The Brun-Hooley sieve. \emph{J. Number Theory} \textbf{81} (2000), 335--350. \doi{10.1006/jnth.1999.2479}. \href{https://ford126.web.illinois.edu/wwwpapers/hooleysieve.pdf}{Authors' version}, \S1, (2)--(3).}
\bibreff{gor}{15}{O. Gorodetsky. A Kubilius model for sieve-theoretic sequences. \emph{Analysis Math.} \textbf{52} (2026), 999--1022. \doi{10.1007/s10476-026-00178-w}. Theorem 2.3, Corollaries 2.4--2.5, (2.5).}
\bibreff{mang}{16}{A. P. Mangerel. On the bivariate Erd\H{o}s--Kac theorem and correlations of the M\"{o}bius function. \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{169} (2020), 547--605. \doi{10.1017/S0305004119000288}. \arx{1612.09544v2}, Theorems 1.7 and 2.3, pp.~5 and 8.}
\clearpage\body\pdfbookmark[2]{References (continued)}{refs2}
{\sffamily\bfseries\fontsize{16}{19}\selectfont\color{ink}References \textcolor{grey}{\mdseries (continued)}\par}
\refbody\setlength{\parskip}{6.2pt}
\bibreff{eps}{17}{P. Erd\H{o}s, C. Pomerance, A. S\'{a}rk\"{o}zy. On locally repeated values of certain arithmetic functions. III. \emph{Proc. Amer. Math. Soc.} \textbf{101} (1987), 1--7. \doi{10.1090/S0002-9939-1987-0897061-6}. Theorem 2.1 and remarks, pp.~2--5.}
\bibreff{ten}{18}{G. Tenenbaum. Note sur les lois locales conjointes de la fonction nombre de facteurs premiers. \emph{J. Number Theory} \textbf{188} (2018), 88--95. \doi{10.1016/j.jnt.2018.01.005}. Theorem 1, p.~89, (2).}
\bibreff{tao}{19}{T. Tao, J. Ter\"{a}v\"{a}inen. \emph{Quantitative correlations and some problems on prime factors of consecutive integers}. \arx{2512.01739v2}, Theorem 1.7, p.~8.}

\bibreff{and}{20}{J. Andreevski. \emph{A Joint Local Limit Theorem for Prime Divisor Counting Functions}. \arx{2610.28328v1}, Theorem 1.1, p.~3, (6)--(8).}
\bibreff{lev}{21}{W. J. LeVeque. On the size of certain number-theoretic functions. \emph{Trans. Amer. Math. Soc.} \textbf{66} (1949), 440--463. \doi{10.1090/S0002-9947-1949-0030993-0}. Cited via \cit{tan}{9, pp.~19--20}.}
\bibreff{llv}{22}{N. Lebowitz-Lockard, J. Vandehey. \href{https://cs.uwaterloo.ca/journals/JIS/VOL26/Lebowitz/lebo10.pdf}{Arithmetic functions that remain constant on runs of consecutive integers}. \emph{J. Integer Seq.} \textbf{26} (2023), 23.8.4. Theorem 2, p.~2.}
\bibreff{epsfour}{23}{P. Erd\H{o}s, C. Pomerance, A. S\'{a}rk\"{o}zy.
\href{https://math.dartmouth.edu/~carlp/PDF/paper112.pdf}{On locally
repeated values of certain arithmetic functions, IV}.
\emph{Ramanujan J.} \textbf{1} (1997), 227--241.
Theorem 3, p.~228, and proof, pp.~236--237.}
\bibreff{hallmax}{24}{R. R. Hall.
The maximum value of the divisor function on short intervals.
\emph{Bull. London Math. Soc.} \textbf{13} (1981), 121--124.
\doi{10.1112/blms/13.2.121}. Cited via \cit{ht}{12, p.~375}.}
\bibreff{epstwo}{25}{P. Erd\H{o}s, C. Pomerance, A. S\'{a}rk\"{o}zy.
\href{https://math.dartmouth.edu/~carlp/PDF/58.pdf}{On locally
repeated values of certain arithmetic functions. II}.
\emph{Acta Math. Hungar.} \textbf{49} (1987), 251--259. See p.~252.}
\pdfbookmark[2]{OEIS entries}{OEIS}\sub{OEIS entries}
\href{https://oeis.org/}{OEIS Foundation Inc., The On-Line Encyclopedia of Integer Sequences}. Entries consulted on 27 December 2026.
\par\medskip
\begin{tabular}{@{}Y{23mm}Y{131mm}@{}}
\toprule
\oeis{366597} & C. Kimberling. Degree distribution of the partition graph. See \Sref{2} for the convention on the first entry.\\
\oeis{006218} & The divisor summatory function $T(n)$.\\
\oeis{002133} & Partitions with exactly two distinct part sizes, counted by $Q(n)$.\\
\oeis{022916} & C. Kimberling. Multinomial coefficients. Interpretation by J. Arndt in terms of comparisons three positions apart, 23 July 2011.\\
\oeis{264557} & R. H. Hardin. Permutations ordered by residue. Formula by A. P. Heinz, 9 July 2016.\\
\oeis{367336} & A. P. Heinz. Permutations with three interlaced up-down subsequences.\\
\bottomrule
\end{tabular}
\par\medskip
\pdfbookmark[1]{Methods, computation and use of AI}{methods}
\sub{Methods, computation and use of AI}
ChatGPT (OpenAI) played a substantial role in this research. It was used to search the literature, formulate auxiliary problems, derive and check results and proofs, and develop the quantitative argument in the appendix. It was also used to write the C++ and Python programs, produce the figures and tables, draft and review the manuscript, and prepare the English text. The source code, numerical tables and verification logs are retained in the working archive.